\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={A Short Proof of the Uniformization Theorem}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\title[The uniformization theorem]{A Short Proof of the Uniformization Theorem}
\author{Luca Blanchi}
\date{December 24, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
We give a short proof that every simply connected Riemann surface is conformally equivalent to the sphere, the plane or the unit disk. The Dirichlet principle gives a meromorphic function with one simple pole. We compute its multiplicity directly by Stokes' theorem, approximating the differential of its imaginary part in $L^2$ away from the pole. This proves injectivity without a boundary estimate. The same approximations show that the omitted set is empty, a point or a horizontal line segment.
\end{abstract}
\maketitle

\begin{theorem}\label{main}
Every connected simply connected Riemann surface is conformally equivalent to exactly one of $\widehat{\mathbb C}$, $\mathbb C$ and $\mathbb D$.
\end{theorem}

We follow the Dirichlet approach of Hilbert and Courant \cite{Hilbert,Courant}. Koebe \cite[pp. 61--65]{Koebe} used variations of the potential and the geometry of its level curves to prove injectivity. For the more general theory of parallel slits on planar surfaces see Ahlfors and Sario \cite[Chapter III, 11C--G]{AS}.

Our starting point is Donaldson's construction of a meromorphic function $f=w+iu$ with one simple pole \cite[Chapter 10, Proposition 31 and Lemma 15]{Donaldson}. In the noncompact case Donaldson proves that $u$ tends to zero at infinity and computes the degrees of the proper maps over the two half-planes. We instead pull back a primitive $H(x,y)\,dy$ of a test area form and approximate only the factor $du$ in $H(w,u)\,du$. Stokes' theorem then gives the same multiplicity formula on compact and noncompact surfaces. For a different proof using Green functions and dipole Green functions see Marshall \cite{Marshall}.

\section{A meromorphic function with one simple pole}

Let $X$ be the surface. The $L^2$ norm of a real one-form is independent of the choice of conformal metric. In a conformal coordinate $z=x+iy$ we use $*dx=dy$ and $*dy=-dx$, so that $d{*}dh=(h_{xx}+h_{yy})\,dx\wedge dy$.

Fix $p\in X$ and a coordinate $z$ centered at $p$. Choose a smooth cutoff $\chi$ equal to one near $p$ and supported in a relatively compact square in the chart. On $X\setminus\{p\}$ put
\[
 s=\chi\operatorname{Im}(1/z),\qquad t=\chi\operatorname{Re}(1/z),
\]
extending both by zero outside the chart. The form $\rho=d{*}ds$ on the punctured surface extends by zero across $p$. Its integral is zero by Stokes' theorem outside a small coordinate disk, since $\operatorname{Im}(1/z)$ has zero flux across the circle.

The functional $d\phi\mapsto\int_X\phi\rho$ on $dC_c^\infty(X;\mathbb R)$ is well defined and bounded in $L^2$. Indeed, subtract the mean of $\phi$ on the square and apply Poincaré and Cauchy--Schwarz. By the Riesz representation theorem on the closure of this space there is a real one-form $\alpha$ in that closure with
\[
 \int_X d\phi\wedge *\alpha=\int_X\phi\rho
 \qquad(\phi\in C_c^\infty(X;\mathbb R)).
\]

Choose $\phi_j\in C_c^\infty(X;\mathbb R)$ with $d\phi_j\to\alpha$ in $L^2$. Subtracting the mean on the same square gives functions $v_j$ constant outside compact sets. By Poincaré's inequality they are Cauchy in $H^1$ on the square. On an overlapping coordinate square the gradient again controls $v_j-v_l$ up to its mean, and the $L^2$ norm on the overlap controls the remaining constant. Finite chains of such squares reach every compact set. Thus $v_j\to v$ in $H^1_{\mathrm{loc}}(X)$ with $dv=\alpha$.

It follows that $d{*}dv=-\rho$ weakly. Hence $u=s+v$ is weakly harmonic off $p$, and $v$ is weakly harmonic near $p$.

Both functions are smooth wherever they are weakly harmonic. Indeed, convolve locally with smooth radial approximate identities. The convolutions are harmonic on smaller disks and converge in local $L^2$. The mean-value property and Cauchy--Schwarz make them uniformly Cauchy on still smaller disks. The limit has the mean-value property and is smooth since it agrees locally with its convolution with any sufficiently small smooth radial kernel of integral one. In particular $v$ is smooth on $X$.

Near $p$ we have $dt=-*ds$. Hence $-*du-dt$ extends smoothly across $p$ as $-*dv$. It is closed, so simple connectedness gives a real function $h$ with $dh=-*du-dt$. The Cauchy--Riemann equations now show that
\[
 f=w+iu,\qquad w=t+h,
\]
is meromorphic with just one pole, of principal part $1/z$ at $p$. Outside every neighborhood of $p$ both $du$ and $dw=-*du$ have finite $L^2$ norm.

Replace $v_j$ by $\lambda v+(1-\lambda)v_j$ for a fixed smooth compactly supported cutoff $\lambda$ equal to one near $p$. Local $H^1$ convergence controls the extra term $(v-v_j)d\lambda$ in $L^2$. Thus $u_j=s+v_j$ agrees with $u$ on a fixed punctured neighborhood of $p$ and equals a constant $c_j$ outside a compact set. We have $u_j\to u$ in $H^1_{\mathrm{loc}}$ off $p$ and $du_j\to du$ in $L^2$ outside every neighborhood of $p$.

\section{Multiplicity by Stokes' theorem}

\begin{lemma}\label{area}
For every $a\in C_c^\infty(\mathbb C;\mathbb R)$,
\begin{equation}\label{mass}
 \int_{X\setminus\{p\}}f^*(a\,dx\wedge dy)=\int_{\mathbb C}a\,dx\,dy.
\end{equation}
In particular $f$ is injective.
\end{lemma}

\begin{proof}
Choose $R$ large enough that $\operatorname{supp}a\subset\{|z|<R\}$ and the local inverse at the simple pole maps $\{|z|>R\}\cup\{\infty\}$ onto a disk $B$ about $p$ with $u_j=u$ near $\overline B\setminus\{p\}$. On $Y=X\setminus B$ put
\[
 H(x,y)=\int_0^x a(t,y)\,dt,\qquad \eta_j=H(w,u)\,du_j.
\]
Both first derivatives of $H$ are bounded since $a$ has compact support. Thus $d(H\circ f)\in L^2(Y)$. Each $\eta_j$ has compact support in $Y$ because $du_j$ does. By Stokes' theorem,
\[
 \int_Y d(H\circ f)\wedge du_j
 =\int_{\partial Y} H(w,u)\,du
 =\int_{|z|=R}H(x,y)\,dy
 =\int_{\mathbb C}a\,dx\,dy.
\]
The circle has positive orientation because the interior side of $Y$ maps locally to $|z|<R$. The last equality uses $d(H\,dy)=a\,dx\wedge dy$. Since
\[
 \left|\int_Y d(H\circ f)\wedge(du_j-du)\right|
 \le \|d(H\circ f)\|_2\,\|du_j-du\|_2\longrightarrow0,
\]
the left side of the preceding identity converges to the integral of $f^*(a\,dx\wedge dy)$ over $Y$. The pullback vanishes on $B\setminus\{p\}$, proving \eqref{mass}.

If two distinct points had the same finite image, the local normal form of a holomorphic map would give two inverse branches on a small disk of nearby values, with disjoint images. Choose a nonnegative, nonzero $a$ supported in that disk. The two branches alone contribute twice the right side of \eqref{mass}, and the pullback is nonnegative everywhere. This is impossible. The pole is unique.
\end{proof}

\section{The omitted set}

By injectivity $f$ is a conformal equivalence onto $D=f(X)$. Since $\infty\in D$, the complement $K=\widehat{\mathbb C}\setminus D$ is a compact subset of $\mathbb C$.

If nonempty, $K$ is connected. Indeed, suppose $K=A\sqcup B$ for disjoint nonempty compact sets and choose $a_0\in A$, $b_0\in B$. Take a fine square grid with neither point on a grid line. The union of the closed squares meeting $A$ contains $A$ in its interior and misses $B$. Its oriented boundary lies in $D$, and the integral of
\[
 \left(\frac1{z-a_0}-\frac1{z-b_0}\right)dz
\]
over it is $2\pi i$ by the winding numbers of the squares. Yet the form is holomorphic on $D$, including at infinity, so it has a primitive there by simple connectedness.

We use horizontal sections as in Courant \cite[Chapter II, pp. 58--60]{Slits}. Put $U_j=u_j\circ f^{-1}$ on $D\cap\mathbb C$ and extend it by $c_j$ on $K$. This extension is smooth because $u_j=c_j$ outside a compact set whose image is disjoint from $K$. Write $y=\operatorname{Im}z$. On every bounded rectangle $Q$,
\begin{equation}\label{horizontal}
 \|\partial_x U_j\|_{L^2(Q)}\longrightarrow0.
\end{equation}
Indeed, $\partial_x U_j$ vanishes on $K$. On $Q\cap D$ it equals $\partial_x(U_j-y)$, whose $L^2$ norm is bounded by the Dirichlet norm of $u_j-u$ on $f^{-1}(Q\cap D)$ by conformal invariance. This preimage avoids a neighborhood of $p$. Also $U_j\to y$ in $L^2$ on compact subsets of $D\cap\mathbb C$ by local convergence.

If the vertical projection of $K$ contains two distinct points, it contains a nondegenerate closed interval $I$ by connectedness. Choose a bounded closed interval $J$ containing the horizontal projection of $K$ in its interior and a nondegenerate closed subinterval $J_0\subset J$ disjoint from that projection. On each $J\times\{y\}$ with $y\in I$, the function $U_j$ takes the value $c_j$ somewhere. Hence for $x\in J_0$,
\[
 |U_j(x,y)-c_j|^2\le |J|\int_J|\partial_x U_j(r,y)|^2\,dr.
\]
Integrating over $J_0\times I$ and using \eqref{horizontal} gives $U_j-c_j\to0$ in $L^2$ there. But $U_j\to y$ on the same rectangle in $L^2$, and a nonconstant function cannot be an $L^2$ limit of constants.

Consequently $K$ is empty, a point or a closed horizontal segment. The first two cases give the sphere and the plane. In the last case an affine change sends the segment to $[-1,1]$. The map
\[
 \zeta\longmapsto \tfrac12(\zeta+\zeta^{-1}),\qquad 0\longmapsto\infty,
\]
takes $\mathbb D$ conformally onto $\widehat{\mathbb C}\setminus[-1,1]$. Indeed, for finite $z$ off the slit the roots of $\zeta^2-2z\zeta+1=0$ are reciprocal and neither has modulus one, so exactly one lies in $\mathbb D$. The three surfaces are inequivalent by compactness of the sphere and Liouville's theorem. This proves Theorem~\ref{main}.\qed

\end{document}